\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\OO}{\mathcal O}
\newcommand{\Y}{\mathcal Y}
\newcommand{\PP}{\mathbb P}
\newcommand{\Gm}{\mathbb G_m}
\DeclareMathOperator{\Spec}{Spec}

\hypersetup{pdftitle={Murphy's law for isolated rational threefold singularities of prescribed canonical index},
  pdfauthor={Sayed Barez},pdfsubject={Deformation theory of rational threefold singularities}}

\title{Murphy's law for isolated rational threefold singularities of prescribed canonical index}
\author{Sayed Barez}
\date{}

\begin{document}
\maketitle
\begin{abstract}
For every integer \(r\ge2\), we prove Murphy's law for the ordinary miniversal deformation spaces of isolated rational threefold singularities of canonical index exactly \(r\). More precisely, if \(A\) is the completed local ring at a complex point of a scheme of finite type over \(\Z\), after base change to \(\C\), we construct a normal rational affine threefold with a unique singular point of index \(r\) whose miniversal ring is \(A[[z_1,\ldots,z_N]]\). The canonical index-one cover is an isolated Gorenstein singularity of geometric genus one and has the same universality. One index-one cone works simultaneously for any prescribed finite list of indices. The construction uses pluricanonical cones on a rational blow-up with two root divisors. An explicit weight calculation and a small-extension gluing argument determine the full ordinary deformation hull, including deformations that change the grading. We also obtain nonsmoothability, compatibility of the canonical powers with Artin deformation, an arithmetic form of the hull over Witt vectors, and examples with unbounded seminormalization diagonal exponent at each fixed index.
\end{abstract}

\section{Introduction}
Murphy's law concerns the local complexity of parameter spaces of geometrically constrained objects. Vakil established universality for, among other moduli problems, the deformation spaces of isolated normal Cohen--Macaulay threefold singularities \cite[Theorem 1.1 M7 and Section 6.7]{vakil}. We refine this result to rational singularities with a fixed canonical index. The construction also determines the ordinary deformation space of the canonical cover.

All varieties in the main theorem are over \(\C\). For a finite-type scheme \(S\) over \(\Z\) and a complex point \(p\in S(\C)\), write
\[
 A=\widehat{\OO}_{S\times_{\Spec\Z}\Spec\C,p}.
\]
Thus a completed parameter singularity of finite type over \(\Z\) is represented by \(A\), and its stabilization is a ring \(A[[z_1,\ldots,z_N]]\). This is the completed form of the singularity types used in Murphy's law.

By an ordinary deformation of a singularity we mean a flat deformation over a local Artin \(\C\)-algebra equipped with an identification of its closed fiber. We consider the full deformation functor, allowing all such deformations, including those changing a grading. A miniversal ring is a hull for this functor. For a normal singularity, its canonical index is the least positive integer such that the corresponding reflexive power of its canonical sheaf is invertible in a neighborhood of the point. When that index is finite the singularity is \(\mathbb Q\)-Gorenstein. We use rational singularity in the characteristic-zero sense of vanishing higher direct images of the structure sheaf under resolution.

\begin{theorem}[Murphy's law at prescribed index]\label{thm:main}
Let \(A\) be as above. For each integer \(r\ge2\) there exists a normal affine threefold \(Z_r\), rational as a variety, with a unique singular point \(o_r\), satisfying the following properties.
\begin{enumerate}
\item The point \(o_r\) is a rational singularity of canonical index exactly \(r\).
\item A miniversal ring of the completed singularity \(\widehat{\OO}_{Z_r,o_r}\) is isomorphic, as a complete local \(\C\)-algebra, to \(A[[z_1,\ldots,z_{N_r}]]\) for some nonnegative integer \(N_r\).
\item The canonical index-one cover \((Z_1,o_1)\to (Z_r,o_r)\) has an isolated Gorenstein vertex of geometric genus one. A miniversal ring of \(\widehat{\OO}_{Z_1,o_1}\) is similarly isomorphic to \(A[[w_1,\ldots,w_{N_1}]]\).
\end{enumerate}
For any finite set of prescribed indices, all of these singularities can be chosen as quotients of the same \(Z_1\), using the corresponding Veronese section rings.
\end{theorem}

Theorem~\ref{thm:main} gives ordinary miniversal rings, including their nilpotent structure. In particular any number of components, prescribed equations, and nonreduced behavior allowed by the finite-type input may occur at each fixed canonical index.

The main geometric step is to retain an incidence configuration on a rational surface while choosing a sufficiently positive pluricanonical polarization. We blow up a framed configuration of points in the plane and mark the disjoint strict transforms of its lines. Taking a root along those curves and a second root along a high transverse curve makes the canonical bundle of the resulting smooth stack ample. The puncture of its pluricanonical cone is a smooth scheme when the selected index is prime to the two root orders. This realizes the precise canonical index on the affine threefold.

The deformation calculation uses the Atiyah extension of the pluricanonical bundle. In its nonzero weights, all negative tangent groups and all positive obstruction groups vanish. At index two the positive weight contributes a free factor of dimension equal to the tangent dimension of the marked surface. At index one the degree-one Euler boundary gives an additional explicitly computable factor. In Section~\ref{sec:hull}, a gluing calculation projects the obstruction of an arbitrary lift onto the degree-zero deformation problem. It then proves the lifting criterion for unrestricted deformations. This is essential for identifying the entire miniversal ring.

\section{An incidence configuration and a transverse divisor}\label{sec:pair}

We recall the precise incidence input. Lee and Vakil's scheme-theoretic Mn\"ev--Sturmfels universality theorem constructs an incidence scheme of labeled points and lines with a smooth morphism near the desired configuration to a prescribed affine scheme of finite type over \(\Z\) \cite[Theorem 1.3, Definition 1.2 and Section 2.1]{leevakil}. Four marked points form a projective frame. The marked points are distinct, the marked lines are distinct, and each pair of marked lines meets at a marked point. The conditions are scheme-theoretic incidence and nonincidence conditions. The smooth morphism can be taken over our chosen complex point after base change. Indeed, choose a closed specialization of its image in the finite-type scheme over \(\Z\), apply the incidence construction there, and use openness of the smooth image, which contains the original point. The nonempty fiber after base change to \(\C\) has a complex point. A smooth morphism at such a point gives a power series extension of the completed local input ring.

We may add general marked lines so that there are at least four. Mark their pairwise intersections and add general marked points on the new lines as needed. Over the original incidence scheme these choices are smooth on the open subset forbidding additional coincidences, since the added intersections are determined by the pairs of distinct lines. Consequently the completed incidence ring retains the prescribed type.

Let \(Y\) be the blow-up of \(\PP^2\) at the marked points and let \(C\) be the union of the strict transforms of the marked lines. Its components are disjoint smooth rational curves. By Vakil's incidence-to-pair correspondence \cite[Proposition 3.2]{vakil}, the deformation hull of \((Y,C)\) is the completed incidence ring. The marking of each component is recovered on Artin thickenings from its identification on the closed fiber. We have
\begin{equation}\label{eq:rational-surface}
 H^1(Y,\OO_Y)=H^2(Y,\OO_Y)=0,\qquad H^0(Y,T_Y)=0.
\end{equation}
The first two vanishings follow because \(Y\) is a rational surface. A vector field on \(Y\) descends across the blown-up points to the plane and must vanish at those points. A projective frame has trivial infinitesimal stabilizer, proving the last vanishing.

Choose a very ample divisor \(H\) on \(Y\) satisfying
\begin{equation}\label{eq:KH}
                    (K_Y+C)\cdot H>0.
\end{equation}
Such an \(H\) can be taken to be a sufficiently large multiple of the pullback of a plane line minus the sum of the exceptional curves. The plane degree of \(K_Y+C\) is the number of marked lines minus three and is positive. For a sufficiently large integer \(d\), a general member
\[
                         B\in |dH|
\]
is smooth and irreducible and meets \(C\) transversely. Let \(P\) be a deformation hull of the marked pair with both divisors \((Y,C,B)\). The map forgetting \(B\) is smooth. Across a small extension of Artin rings the line bundle of \(B\) lifts uniquely in isomorphism class by \eqref{eq:rational-surface}, and a defining section lifts because \(H^1(Y,\OO_Y(B))=0\) for large \(d\). Smoothness and transversality are preserved in the lifted pair. Hence
\begin{equation}\label{eq:P}
                         P\simeq A[[v_1,\ldots,v_M]]
\end{equation}
for some \(M\ge0\). Put
\begin{equation}\label{eq:t}
                 t=\dim_{\C} H^1(Y,T_Y(-\log(C+B))).
\end{equation}
This is the tangent dimension of \(P\). Indeed the deformations of the pair are obtained from smooth affine charts preserving the boundary divisors, with gluing controlled infinitesimally by the logarithmic tangent bundle. On an affine chart and its affine intersections the pair is infinitesimally trivial, since the divisors are smooth with simple normal crossings and the logarithmic tangent bundle has vanishing higher cohomology on affines. These descriptions also follow from the standard local étale-coordinate form of a simple normal crossing pair.

\section{The root surface and the affine cone}\label{sec:cone}

Fix a finite set \(\mathcal I\) of positive indices containing \(1\) and all desired indices \(r\). Choose distinct primes \(a,b\ge3\), both prime to every element of \(\mathcal I\). Define the rational divisor
\begin{equation}\label{eq:Q}
 Q=K_Y+(1-1/a)C+(1-1/b)B,\qquad F_m=\lfloor mQ\rfloor
 \quad(m\in\Z).
\end{equation}
For sufficiently large \(d\), \(Q\) is ample. Let \(\rho:\Y\to Y\) be the smooth root stack obtained by taking the \(a\)-th root along \(C\) and the \(b\)-th root along \(B\). At a point where the divisors have local parameters \(x,y\), this is the quotient of the chart
\[
 x=u^a,\qquad y=v^b
\]
by \(\mu_a\times\mu_b\), acting separately on \(u\) and \(v\). Away from a divisor its corresponding root is omitted. Denote by \(\widetilde C,\widetilde B\) the reduced inverse images and use \(K\) for the canonical line bundle of \(\Y\). The differential formula in the local charts gives
\begin{equation}\label{eq:canonical-root}
 K=\rho^*K_Y+(a-1)\widetilde C+(b-1)\widetilde B,
 \qquad \rho_*K^m=\OO_Y(F_m).
\end{equation}
We use additive notation for divisor classes and multiplicative notation for tensor powers of line bundles. The pushforward is exact because the chart groups are finite and their orders are invertible, so cohomology is computed by the pushed-forward sheaves on \(Y\).

For \(s\in\mathcal I\) consider
\begin{equation}\label{eq:ring}
 R_s=\bigoplus_{j\ge0}H^0(\Y,K^{sj}),\qquad
 Z_s=\Spec R_s,\qquad o_s=V((R_s)_{>0}).
\end{equation}
This is the normal finite-type section ring of \(sQ\), with punctured cone
\begin{equation}\label{eq:puncture}
 \begin{split}
 U_s&=Z_s\setminus\{o_s\}
      =\Spec_Y\left(\bigoplus_{j\in\Z}\OO_Y(F_{sj})\right)\\
    &=(K^{-s})^\times\xrightarrow{\ \pi\ }\Y.
 \end{split}
\end{equation}
Here \((K^{-s})^\times\) denotes the complement of the zero section. The description by the relative spectrum is the punctured-cone construction for ample rational divisors \cite[Notation 1.1]{watanabe}. The second description follows by taking invariants in the Laurent fiber coordinate on each root chart.

\begin{lemma}\label{lem:puncture}
The variety \(Z_s\) is rational as a variety and \(U_s\) is smooth. The canonical index of \(Z_s\) at the vertex is exactly \(s\). For \(s\ge2\), the canonical index-one cover is \(Z_1\to Z_s\), induced by the \(s\)-th Veronese inclusion.
\end{lemma}
\begin{proof}
At a crossing of the two root divisors, the stabilizer acts on a canonical fiber by the product of two primitive characters. Its \(s\)-th power is again faithful because \(\gcd(s,ab)=1\) and \(\gcd(a,b)=1\). The same holds at points lying on just one root divisor. Consequently each stabilizer acts freely on the nonzero fiber of \(K^{-s}\). Locally the chart with an invertible fiber coordinate maps finite étale to the quotient, so \(U_s\) is a smooth scheme. Its function field is \(\C(Y)(z)\), where \(z\) is the generic Laurent fiber coordinate. Since \(Y\) is rational, this field is purely transcendental of degree three.

The relative logarithmic differential in the fiber coordinate yields
\[
                         \omega_{U_s}=\pi^*K.
\]
The \(s\)-th tensor power is trivialized by the tautological nonzero fiber. Suppose that the \(i\)-th reflexive canonical power, with \(0<i<s\), were locally free at the vertex. It is the finite graded rank-one reflexive module obtained by extending \(\pi^*K^i\) from \(U_s\). Local freeness at the homogeneous maximal ideal implies, by graded Nakayama, that it is generated by one homogeneous element there. That element generates everywhere, because the support of a nonzero finitely generated graded cokernel on the cone would contain the vertex. Its restriction would give a nowhere vanishing homogeneous section, trivializing \(K^{i+sj}\) on \(\Y\) for some integer \(j\). This is impossible, since \(i+sj\ne0\) and \(K\) is ample in the sense that a positive power descends to an ample line bundle. The same test holds after completion by faithful flatness. Thus the index is exactly \(s\), and the vertex is singular for \(s\ge2\).

Taking the \(s\)-th root of the tautological trivialization on \(U_s\) gives \(U_1\). Extending the summands by reflexivity across the vertex recovers the finite cover \(Z_1\to Z_s\). Equivalently the modules of sections of the canonical powers are grouped by the congruence classes of the exponent of \(K\) modulo \(s\), and their sum, with its natural multiplication, is \(R_1\). This identifies the canonical cover on both the affine varieties and their completed local germs.
\end{proof}

\section{Uniform cohomology and the nonzero deformation weights}\label{sec:weights}

We first compute Serre duality on \(\Y\) in the required form. For a vector bundle \(V\),
\begin{equation}\label{eq:dualpush}
 \rho_*(V^\vee\otimes K)\simeq (\rho_*V)^\vee\otimes K_Y.
\end{equation}
On a completed root chart choose an eigenbasis by lifting a basis on the fiber and averaging over the stabilizer. An invariant generator for a character at the \(a\)-th root uses the least power \(u^i\) canceling that character, with \(0\le i<a\). Its dual generator, with the canonical differential, uses \(u^{a-1-i}du\). Their pairing yields \(u^{a-1}du=dx/a\). At a crossing the two independent calculations multiply. This proves the perfect pairing and local freeness of the indicated pushforwards. With exact pushforward, ordinary Serre duality on \(Y\) gives the duality on \(\Y\) used below.

\subsection{Twists by the canonical bundle}
\begin{lemma}\label{lem:vanishing}
After increasing \(d\), for every integer \(m\ge2\),
\begin{equation}\label{eq:large-vanish}
 H^{>0}(\Y,K^m)=0,\qquad
 H^1(\Y,\Omega^1_{\Y}\otimes K^m)=0.
\end{equation}
\end{lemma}
\begin{proof}
We first prove uniformly for \(m\ge2\) that
\[
 H^{>0}(Y,G(F_m))=0
 \quad\text{for }G=\OO_Y\text{ or }\Omega^1_Y.
\]
Set \(M_0=ab\) and write \(m=m_0+\ell M_0\) with \(2\le m_0\le M_0+1\), \(\ell\ge0\). Write \(F_m(d)\) for the linear equivalence class obtained when \(B\sim dH\) and choose \(d_0\) such that \(F_{M_0}(d_0)\) is ample. Then
\begin{equation}\label{eq:uniform}
 \begin{split}
 F_m(d)\sim {}& F_{m_0}(d_0)+\ell F_{M_0}(d_0)\\
 &+(d-d_0)\lfloor m(1-1/b)\rfloor H.
 \end{split}
\end{equation}
For each of the finitely many \(m_0\), Serre vanishing with respect to the ample divisor \(F_{M_0}(d_0)\) makes \(G(F_{m_0}(d_0)+\ell F_{M_0}(d_0))\) zero-regular with respect to \(H\) for all sufficiently large \(\ell\). All subsequent nonnegative twists by \(H\) have vanishing higher cohomology. For the finitely many remaining values of \((m_0,\ell)\), the coefficient \(\lfloor m(1-1/b)\rfloor\) is positive, so increasing \(d\) proves the asserted vanishing by Serre vanishing. The same argument applies to the required restrictions to each fixed component of \(C\).

Equation~\eqref{eq:canonical-root} now gives the first assertion of \eqref{eq:large-vanish}. In the local root charts the differential bundle has pushforward
\begin{equation}\label{eq:logpush}
 \rho_*(\Omega^1_{\Y}\otimes K^m)
   =\Omega^1_Y(\log D_m)\otimes\OO_Y(F_m),\qquad
 D_m=\mathbf 1_{a\nmid m}C+\mathbf 1_{b\nmid m}B.
\end{equation}
For the \(a\)-th root, \(dx/x=a\,du/u\). The logarithmic differential is permitted precisely when the invariant generator of the pushed-forward canonical power has a positive exponent of \(u\), which is the condition \(a\nmid m\). The other divisor is analogous. Taking the residue sequence of the normal crossing divisor \(D_m\), the remaining terms to control are \(H^1(D,\OO_D(F_m))\) for its components \(D\). Those on \(C\) vanish by \eqref{eq:uniform} and the uniformly increasing degrees on each fixed curve.

For \(D=B\), adjunction and duality reduce the assertion to
\begin{equation}\label{eq:residue-B}
                  (F_m-K_Y-B)\cdot H>0.
\end{equation}
When \(m=2\), both \(a,b\ge3\), so the left-hand side is exactly \((K_Y+C)\cdot H\), positive by \eqref{eq:KH}. When \(m\ge3\), the coefficient of \(B\) in \(F_m-K_Y-B\) is \(\lfloor m(1-1/b)\rfloor-1\ge m/6\). All the other coefficients grow at most linearly with \(m\), and \(B\sim dH\). Thus \eqref{eq:residue-B} holds for all \(m\ge3\) once \(d\) is sufficiently large. The residue sequence proves the second assertion of \eqref{eq:large-vanish}.
\end{proof}

The sheaves \(K^0\) and \(K^1\) push to \(\OO_Y\) and \(K_Y\), respectively. Hence \eqref{eq:rational-surface}, Lemma~\ref{lem:vanishing} and duality give
\begin{equation}\label{eq:all-structure}
 H^1(\Y,K^m)=0\quad(m\in\Z),\qquad
 \dim_{\C}H^2(\Y,K^m)=\mathbf1_{m=1}\quad(m\ge0).
\end{equation}

\begin{proposition}\label{prop:rational}
The variety \(Z_s\) is Cohen--Macaulay for every \(s\in\mathcal I\). For \(s\ge2\) its vertex is a rational singularity. The vertex of \(Z_1\) is an isolated Gorenstein singularity of geometric genus one.
\end{proposition}
\begin{proof}
By \eqref{eq:puncture} and \eqref{eq:all-structure}, \(H^1(U_s,\OO_{U_s})=0\). The normal section ring has depth at least two and the local cohomology at the vertex in degree two agrees with this first cohomology on the puncture. Thus it has depth three. By Lemma~\ref{lem:puncture}, \(Z_1\) has trivial reflexive canonical module and is Cohen--Macaulay, hence Gorenstein.

The hypotheses of Watanabe's rationality formula \cite[Theorem 3.3]{watanabe} hold because \(Y\) is smooth in characteristic zero, \(sQ\) is ample and the fractional support of \(sQ\) has simple normal crossings. For a resolution \(f_s:\widetilde Z_s\to Z_s\) that formula computes the positive higher direct images by
\[
 \Gamma(Z_s,R^if_{s*}\OO_{\widetilde Z_s})
   \simeq \bigoplus_{j\ge0}H^i(Y,\OO_Y(F_{sj}))\quad(i>0).
\]
For \(s\ge2\) all terms vanish by \eqref{eq:all-structure}. For \(s=1\) the only nonzero contribution is one-dimensional in cohomological degree two and grading degree one. This gives geometric genus one and proves that the vertex of \(Z_1\) is singular, completing the proof.
\end{proof}

\subsection{The Euler extension and its weights}
Write \(T=T_{\Y}\) and \(\Omega=\Omega^1_{\Y}\). The \(\Gm\)-action on \(U_s\) grades vector fields by their shifts of function degree. Its degree-zero piece gives the Euler extension
\begin{equation}\label{eq:euler}
 0\longrightarrow\OO_{\Y}\longrightarrow E_s\longrightarrow T\longrightarrow0,
 \qquad
 \pi_*T_{U_s}=\bigoplus_{j\in\Z} E_s\otimes K^{sj}.
\end{equation}
In a Laurent chart, a degree-zero vector field consists of a horizontal vector field together with a multiple of the Euler derivation. Changing the Laurent coordinate by a unit changes the horizontal lifting by its logarithmic differential. Thus the extension class is \(\pm c_1(K^s)\), with the sign depending on the coordinate convention. Taking invariant derivations of the root chart gives
\[
 \rho_*T=T_Y(-\log(C+B)).
\]
By \eqref{eq:rational-surface} and \eqref{eq:all-structure}, the projection in \eqref{eq:euler} induces isomorphisms
\begin{equation}\label{eq:degreezero}
 H^1(\Y,E_s)\simeq H^1(\Y,T),\qquad
 H^2(\Y,E_s)\simeq H^2(\Y,T).
\end{equation}

\begin{proposition}[Opposite-weight vanishing]\label{prop:weights}
For every selected index \(s\),
\begin{equation}\label{eq:weights}
 H^1(U_s,T_{U_s})_{<0}=0,\qquad
 H^2(U_s,T_{U_s})_{>0}=0.
\end{equation}
Moreover the dimension of the strictly positive tangent part is
\begin{equation}\label{eq:fs}
 f_s:=\dim_{\C}H^1(U_s,T_{U_s})_{>0}=
 \begin{cases}
 h^1(Y,\Omega_Y^1)-1+t,&s=1,\\
 t,&s=2,\\
 0,&s\ge3.
 \end{cases}
\end{equation}
\end{proposition}
\begin{proof}
For \(m<0\), duality and Lemma~\ref{lem:vanishing} give \(H^1(\Y,T\otimes K^m)=0\). For \(m>0\), duality gives
\[
 H^2(\Y,T\otimes K^m)^\vee=H^0(\Y,\Omega\otimes K^{1-m}).
\]
At \(m=1\) this is \(H^0(Y,\Omega^1_Y)=0\). In dimension two there is a canonical isomorphism \(\Omega\simeq T\otimes K\). The generically invertible differential gives an injection \(T\hookrightarrow\rho^*T_Y\). For \(m=2\) the resulting space of sections vanishes by \(H^0(T_Y)=0\). For \(m\ge3\), pushing forward gives an injection into \(H^0(Y,T_Y(F_{2-m}))\). For every \(q\ge1\), the line bundle of
\[
 -F_{-q}=qK_Y+\lceil q(1-1/a)\rceil C+\lceil q(1-1/b)\rceil B
\]
has a nonzero section once \(d\) is sufficiently large, uniformly in \(q\). Indeed the residue-class argument of \eqref{eq:uniform} works with the ceilings in place of floors and the positive coefficient of \(B\). Multiplication by such a section embeds \(T_Y(F_{2-m})\) into \(T_Y\). This proves the vanishing of \(H^2(\Y,T\otimes K^m)\) for all \(m>0\).

Among the positive values of \(m\), only \(m=1\) contributes \(H^2(\Y,K^m)\). The connecting map of \eqref{eq:euler} after twisting by \(K\) is
\[
 H^1(\Y,T\otimes K)\longrightarrow H^2(\Y,K).
\]
Its dual sends the constant section \(1\) to \(\pm c_1(K^s)\) in \(H^1(\Y,\Omega)\). This class is nonzero. A positive multiple is the pullback of the class of an ample line bundle on \(Y\) and the pullback is an isomorphism on \(H^1(\Omega^1)\) by the local formula \eqref{eq:logpush} at \(m=0\). The connecting map is therefore surjective. The extension \eqref{eq:euler} and \eqref{eq:all-structure} now prove \eqref{eq:weights}.

For weight \(m=1\) the tangent contribution has dimension \(h^1(Y,\Omega_Y^1)-1\), by \(T\otimes K\simeq\Omega\) and the surjectivity just established. For \(m\ge2\), use \eqref{eq:all-structure} and duality to obtain
\[
 H^1(\Y,E_s\otimes K^m)\simeq H^1(\Y,T\otimes K^m),\qquad
 H^1(\Y,T\otimes K^m)^\vee\simeq H^1(\Y,T\otimes K^{2-m}).
\]
The latter vanishes for \(m>2\). At \(m=2\) it has dimension \(t\), the full tangent dimension of the logarithmic pair. Only the multiples of \(s\) appear as weights in \eqref{eq:euler}. Summing those contributions proves \eqref{eq:fs}.
\end{proof}

\section{The full ordinary deformation hull}\label{sec:hull}
\begin{theorem}[Explicit miniversal ring]\label{thm:hull}
Let \(P\) be the hull of the marked pair in \eqref{eq:P} and let \(f_s\) be given by \eqref{eq:fs}. The full ordinary deformation functor of \(\widehat{\OO}_{Z_s,o_s}\) has hull
\begin{equation}\label{eq:hull}
                            P[[y_1,\ldots,y_{f_s}]].
\end{equation}
\end{theorem}
\subsection{Deformations of the punctured cone}
First, the marked affine deformation category of \(Z_s\) agrees with that of \(U_s\). Across a small extension with kernel \(J\) killed by the maximal ideal, the kernel sheaf on a flat lift is \(J\otimes\OO_{U_s}\). Since \(H^1(U_s,\OO)=0\), global sections lift, and their kernel is \(J\otimes R_s\), as negative powers of \(K\) have no sections. Thus the algebra of sections is flat by the small-extension flatness criterion, inductively, and finitely generated by lifting generators. On the principal affines of \(Z_s\) missing the vertex, localization computes the sections of the corresponding lifted opens by the same exact sequence and induction. Nilpotent thickenings of affine schemes are affine. These opens cover the punctured scheme. Hence it is recovered as the punctured spectrum of its sections. The same induction recovers the original affine deformation in the opposite direction. By \cite[Lemma 93.12.5]{stacks} completion gives a smooth morphism of deformation categories inducing an isomorphism on tangent spaces, since \(Z_s\) is finite type and smooth away from the vertex. A hull on \(U_s\) therefore suffices.

\subsection{The graded overlap maps}

Use a finite affine chart cover of the pair on \(Y\). Its intersections and their preimages on \(U_s\) are affine. A marked deformation of the pair can be written as overlap gluings of trivial affine deformations preserving the divisors. Any such overlap automorphism gives a graded overlap on \(U_s\), functorially. This follows either from the two root constructions and the relative canonical bundle or directly from the Laurent algebra whose \(j\)-th component consists of \((sj)\)-canonical tensors with pole allowances \(\lfloor sj(1-1/a)\rfloor,\lfloor sj(1-1/b)\rfloor\). Negative allowances impose zeros. The map on infinitesimal automorphisms
\[
        T_Y(-\log(C+B))\ \longrightarrow\ \rho_* E_s
\]
is a map of sheaves of complex vector spaces. It is a right inverse to projection, since the degree-zero functions are the functions on the base. In particular by \eqref{eq:degreezero} the induced maps in cohomological degrees one and two are isomorphisms. The map itself need not be \(\OO_Y\)-linear.

\subsection{Constructing the formal family}

Construct a formal family by giving the overlap maps this prescribed graded part and allowing factors that are identity modulo the Artin maximal ideal and raise the grading strictly in their difference from identity. Such factors always lift, individually, through small extensions of bases. In characteristic zero their logarithms are derivations increasing degree, with coefficients in the maximal ideal. Indeed the finite binomial expansion \((1+h)^\lambda\) for the nilpotent difference \(h\) is multiplicative at every nonnegative integer \(\lambda\), hence identically, and differentiating at zero gives the logarithm. Lift the derivation with coefficients in the maximal ideal by projectivity of the relative differentials of the smooth affine chart algebra. Retaining the positive homogeneous components gives a lift with the same degree property. Exponentiate the lifted nilpotent derivation. Derivations decompose into finite sums of homogeneous pieces on an affine intersection by taking degrees on a finite homogeneous generating set. The same lifting argument without a degree restriction applies to individual log-pair transitions, since preserving each divisor ideal implies its preservation by the logarithm.

Given a lift of the graded pair across a small extension, compose its overlap maps on \(U_s\) with provisional lifts of the strictly increasing factors. The triple defects are a \v{C}ech 2-cocycle in strictly positive vector-field weights with coefficients in \(J\). Indeed reduction and the graded cocycle are both identities, and composition of corrections over the small kernel is addition with the central transport. Associativity gives the cocycle identity. By \eqref{eq:weights} a strictly positive 1-cochain corrects the defects. This constructs a compatible filtered family over the truncations of \eqref{eq:hull}, pulling back the universal pair and at first order adding cocycles representing a basis of the positive \(H^1\), with coefficients \(y_i\). Its full tangent map is an isomorphism by \eqref{eq:degreezero} and \eqref{eq:weights}.

\subsection{Unrestricted versality}\label{sec:versality}

To check smoothness for unrestricted deformations, take a map from \eqref{eq:hull} into an Artin algebra and an arbitrary deformation lifting its family over a small extension, with identification on reduction. The arbitrary lift can be written on the same trivial affine charts by smooth affine lifting, respecting the specified reduction. Lift only the individual transitions of the log pair provisionally, without a cocycle requirement. Lift also the positive correction factors. The resulting triple defects have nonnegative degree, and their degree-zero part projects to the triple defects of the log pair. By comparison with the arbitrary lift the full defect is a coboundary in unrestricted vector fields: the differences of the two systems of overlap maps are infinitesimal vector fields giving the requisite 1-cochain. Projection to degree zero commutes with the central \v{C}ech differential. Projecting further onto log vector fields now shows that the obstruction for the log pair vanishes. Thus the log pair lifts.

Lift the homomorphism on \(P\) by versality of that pair and lift the \(y_i\) arbitrarily. The difference of the resulting deformation from the prescribed one, with fixed reduction, is represented by a class in \(H^1(T_{U_s})\otimes J\). Varying the lifted homomorphism by any tangent vector valued in \(J\) changes this class by its Kodaira--Spencer image, because all products of the maximal ideal with \(J\) vanish. The tangent isomorphism cancels the difference, after which the remaining coboundary gives an isomorphism respecting the reduction. This proves the lifting criterion and tangent minimality, establishing Theorem~\ref{thm:hull}. Together with Lemma~\ref{lem:puncture}, Proposition~\ref{prop:rational} and \eqref{eq:P}, this proves Theorem~\ref{thm:main}. \hfill\(\square\)

\begin{corollary}\label{cor:exact}
For every selected \(s\ge3\), the ordinary hull is exactly \(P\). At index two the hull is \(P\) with \(t\) additional power series variables, and the common index-one cover has \(t+h^1(Y,\Omega_Y^1)-1\) additional variables.
\end{corollary}
\begin{proof}
This follows from \eqref{eq:fs} and Theorem~\ref{thm:hull}.
\end{proof}
\section{Consequences for ordinary deformations}\label{sec:consequences}
\subsection{Nonsmoothability}
\begin{proposition}\label{prop:nonsmooth}
After increasing \(d\) if necessary, none of the vertices in Theorem~\ref{thm:main} admits a one-parameter smoothing.
\end{proposition}
\begin{proof}
The filtered representatives supply compatible singular sections through all Artin truncations of any formal deformation. On each affine chart of \(U_s\) let \(\mathcal F^j\) denote Laurent expressions of degree at least \(j\), for \(j\ge0\), as a sheaf on the underlying space of \(Y\). The overlap maps preserve the filtration in both directions. For clarity these are sheaves of complex vector spaces with Artin coefficients. A positive correction need not preserve the base \(\OO_Y\) as a subalgebra, but restriction to smaller base opens is defined by localization, since the image of an invertible function remains invertible by nilpotence. On the central fiber
\[
             \mathcal F^j_0=\bigoplus_{i\ge j}\OO_Y(F_{si})
\]
has vanishing first cohomology by \eqref{eq:all-structure}. Hence global filtered pieces are flat and commute with reduction, by the small-extension exact sequence as above. The zeroth piece gives all global functions by reduction and flatness. The graded quotients of their sections are the sections of the corresponding powers on the lifted graded pair, again by vanishing of first cohomology. In particular the zeroth quotient is the Artin base, giving a section with ideal \(I=\Gamma(\mathcal F^1)\).

Let \(j_0=1\) for \(s\ge2\) and \(j_0=2\) for \(s=1\). Then \(I=\Gamma(\mathcal F^{j_0})\), and \(I^2\subset\Gamma(\mathcal F^{j_0+1})\). The conormal module has a free quotient of rank \(h^0(K^{s j_0})>3\), enlarging \(d\) if necessary by the Hilbert polynomial for the finitely many powers involved. Given an algebraic one-parameter smoothing over a complete discrete valuation ring with complex residue field, apply versality at successive truncations with their fixed reductions to get compatible sections on a vertex neighborhood. Completeness gives a section over the ring. Its finite relative cotangent module has generic rank at least the displayed number, since modulo every power of the uniformizer it has a free quotient of that rank. This contradicts smoothness in relative dimension three at the generic section. The argument applies also to a family completed along the closed vertex, using continuous relative differentials, which agree with the completion of the finite relative differentials for a finite-type family.

\end{proof}
\subsection{Canonical powers}
\begin{proposition}\label{prop:powers}
For every ordinary Artin deformation of \(Z_s\), the reflexive canonical powers are flat and compatible with reduction. The cyclic canonical cover deforms after a choice of trivialization of the \(s\)-th power.
\end{proposition}
\begin{proof}
For a deformation of the punctured scheme the \(s\)-th power of the relative canonical line bundle stays trivial, by \(H^1(U_s,\OO)=0\) and the small-extension sequence of units. For each \(i\), \(H^1(U_s,\omega_{U_s}^i)=0\) by \eqref{eq:all-structure}, summing powers with indices \(i+sj\). Thus extending the relative canonical powers across the missing point by direct image gives flat modules compatible with Artin reduction. On an affine lift this follows by the global-sections induction of Section~\ref{sec:hull} applied to these line bundles, then localization. The modules are finite by lifting finite module generators and nilpotence. Multiplication on the puncture extends, so the cyclic canonical cover deforms over each such Artin base after a choice of trivialization. This explains why the ordinary deformation calculation here also respects the index cover.

\end{proof}

\section{An arithmetic form of the hull calculation}\label{sec:arithmetic}
\begin{theorem}\label{thm:arithmetic}
The hull statement \eqref{eq:hull} holds relatively over \(W(k)\) for \(k=\overline{\mathbf F}_p\) for every prime \(p\), with \(P\) the corresponding completed deformation base of the pair. Here the target \(A\) is the completed local ring after base change of the finite-type input to \(W(k)\) at the specified geometric point. The resulting isolated normal Cohen--Macaulay threefolds over the residue field are rational as varieties and have the indicated canonical indices. Here rationality refers to the birational type of the variety. The following cohomology formula is on the special fiber. The index-one algebra is again Gorenstein, with
\[
           \sum_{j\ge0}\dim H^2(\OO_Y(F_{sj}))
                    =\begin{cases}1&s=1,\\0&s\ge2.\end{cases}
\]
The theorem includes the case \(p\mid r\), in which the fiberwise canonical cover is inseparable.

\end{theorem}
\begin{proof}
Here are the changes needed for the assertion.

\begin{enumerate}
\item The incidence and relative divisor steps hold over \(W(k)\) by the same smooth and \'etale constructions. On the blow-up one may also see the inverse to the incidence construction explicitly. The hyperplane pullback lifts uniquely up to isomorphism by \(H^1(\OO_Y)=H^2(\OO_Y)=0\), and its basis lifts by \(H^1(\OO_Y(H_{\rm plane}))=0\). Each exceptional curve lifts uniquely since its normal bundle is \(\OO_{\mathbf P^1}(-1)\), with both \(H^0,H^1\) zero. The three lifted sections determine a morphism to the plane over the Artin base contracting each lifted exceptional curve to a section, because the restricted bundle is trivial and the exceptional curve has only base functions. The pulled-back ideal of that section generates the ideal of the lifted exceptional curve by reduction and Nakayama. Thus the morphism factors through the blow-up, and the induced isomorphism on the special fiber of the two flat schemes is an isomorphism over the Artin ring. Each lifted line transform maps to a line by restriction of the three sections to its lifted degree-one linear system. Two sections forming a basis centrally still do by base change, and their pencil maps that smooth rational curve isomorphically to the relative line by the same reduction argument. Its transverse intersections with the appropriate exceptional curves lift to sections, imposing the required incidences. The first four point sections fix the projective frame. This gives the claimed inverse on marked deformations.

\item Replace the primes \(a,b\) by coprime integers \(\ge3\) prime to all chosen indices, both congruent to \(1\bmod p\). For example, for \(N\) twice \(p\) times the product of the indices take \(a=1+N,\ b=1+aN\). Root stabilizers are then finite \'etale of order prime to \(p\). The local chart, exact invariants and duality calculations apply as written. For the only weight requiring the Chern class, \(sj=1\), necessarily \(s=1\). Since \(abK=\rho^*(abK_Y+b(a-1)C+a(b-1)B)\), its first differential Chern class is the pullback of \(c_1(K_Y)\) modulo \(p\). This is nonzero by restriction to an exceptional curve where its degree is \(-1\). Thus \eqref{eq:weights} and the formulas for \(f_s\) hold. The vertex at \(s=1\) is singular also directly, since \(H^0(K)=0\) and \(\dim H^0(K^2)>3\).

\item Use affine \'etale-coordinate charts of the smooth pair and choose lifts of these charts over the small extension, with the two divisors given by coordinate equations where present. Overlaps and their punctured cones stay affine by nilpotence. A transition of pairs lifts individually: lift the pullback of each boundary coordinate as a defining equation times a lifted unit, lift remaining coordinates arbitrarily and use formal \'etaleness on the target chart. An isomorphism modulo the small kernel between flat algebras lifted this way is an isomorphism by the small-extension exact sequences. All arguments work also over intersections viewed as open subsets of the coordinate charts. The graded Laurent chart construction uses relative canonical tensors and is functorial for these lifted transitions. Its punctured affine charts are smooth over the Artin base by the tame root description.

\item Replace the logarithm argument by the following lifting lemma. After factoring out the graded transition, work on a single smooth graded chart algebra \(V'\) over a small extension \(D'\to D\) with kernel \(J\). On \(V=V'\otimes D\) the given automorphism reduces centrally to identity and differs from identity only by strictly increasing degrees. By affine smoothness lift it to an endomorphism \(\psi\) of \(V'\). For homogeneous \(x\) of degree \(i\), let
\[
                   h(x)=\operatorname{pr}_{\le i}(\psi(x)-x).
\]
This takes values in \(JV'\), factors additively through the special fiber, and is a derivation there into \(JV'\). Indeed, in expanding \(\psi(xy)-xy\) for homogeneous elements, the nonpositive shift of the product of the two individual differences is zero. A term with a nonpositive shift in one factor has coefficients in \(J\), while the other factor lies in the maximal ideal times \(V'\). The remaining terms have strictly positive shift. This proves the Leibniz rule. Subtract \(h\) from \(\psi\) to obtain an algebra map, since \(\psi\) is centrally identity and \(J^2=0\). It now has precisely the required grading property and is invertible by nilpotence. This proves the lifting lemma without division by integers.

\end{enumerate}

With these replacements the small-kernel projection and versality argument of Section~\ref{sec:hull} works unchanged. In building the family over the first infinitesimal truncation of \eqref{eq:hull}, the graded pair is already available by pullback from \(P\), and the positive corrections are added along the new formal variables only. The tangent map is taken relative to \(W(k)\). No lift of the entire input ring to characteristic zero is assumed.

\end{proof}

For instance, take the input \(\operatorname{Spec}\Z/p^e\). At each specified index the ordinary singularity deforms to a local Artin \(W(k)\)-algebra \(D\) with residue \(k\) exactly when \(p^eD=0\). Indeed existence of such a lift is equivalent to existence of a local homomorphism from the hull, by successive small extensions, and adjoining free formal parameters has no effect. This produces examples lifting to \(W_e(k)\) but not \(W_{e+1}(k)\), including at index two in characteristic two.

\section{Explicit deformation bases}\label{sec:examples}
\subsection{A seminormalization diagonal exponent}
For \(m\ge2\) choose the input \(\operatorname{Spec}\Z[z^m,z^{m+1},\ldots,z^{2m-1}]\) at the monomial origin over \(\C\). The complete hull is
\[
             (\C+z^m\C[[z]])[[u_1,\ldots,u_N]] .
\]
Its seminormalization is \(\C[[z,u_1,\ldots,u_N]]\). Indeed this finite integral birational extension is normal and subintegral: off \(z^m=0\) it is an isomorphism, and on the reduced closed locus both rings give the same power series ring in \(u\). In the completed tensor square of the normalization, let \(I\) be the diagonal ideal of the normalization and \(J\) the ideal generated by differences of elements of the original ring. The least exponent \(e\) such that \(I^e\subset J\) is
\[
                                  e=2m-1 .
\]
The free-variable differences are already in the smaller diagonal ideal, so it suffices to determine the smallest \(e\) such that
\[
            (x-y)^e\in (x^i-y^i:m\le i\le2m-1)
                            \quad\hbox{in }\C[[x,y]] .
\]
Cancel one \(x-y\) and put \(S_j=(x^{j+1}-y^{j+1})/(x-y)\). By the two-term recursion \(S_{j+1}=(x+y)S_j-xy S_{j-1}\), the remaining ideal is \((S_{m-1},S_m)\). These binary forms are coprime since the two consecutive orders have no common nontrivial root of unity. The homogeneous complete intersection has top degree \(2m-3\), by the Koszul resolution. In that degree \((x-y)^{2m-3}\) is nonzero in the quotient. Otherwise, setting \(y=1\), there would be a polynomial of degree at most \(m-3\) taking values \((\zeta-1)^{2m-3}\) at all nontrivial \(m\)-th roots of unity, since \(S_m(\zeta,1)=1\). But the remainder of \((t-1)^{2m-3}\) modulo \(1+\cdots+t^{m-1}\) has coefficient
\[
                    2(-1)^{m-1}\binom{2m-3}{m-2}\ne0
\]
at \(t^{m-2}\). This follows by reducing exponents modulo \(m\) and replacing \(t^{m-1}\) by \(-\sum_{j=0}^{m-2}t^j\). The same argument includes \(m=2\), when the putative polynomial is zero. This proves the formula, since homogeneous membership is unchanged by completion.

Thus a fixed canonical index and rationality of the singularity give no uniform bound on the diagonal exponent of its reduced deformation base. 

\subsection{A nonreduced base}
Take the input defined by \(x^3=0\). The hull is precisely \(\C[[x,u_1,\ldots,u_N]]/(x^3)\). Petracci's theorem excludes this ring for isolated \(\mathbb Q\)-Gorenstein toric singularities \cite[Theorem B]{petracci}. By Theorem~\ref{thm:main} it occurs at each prescribed index on an isolated rational singularity with an effective one-dimensional torus action.

\end{document}